\documentclass[11pt]{amsart}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=teal!60!black,urlcolor=blue!60!black}
\hypersetup{pdftitle={An ensnaring wedge of two non-ensnaring graphs},pdfauthor={Jesse Silver}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Z}{\mathbb{Z}}
\title{An ensnaring wedge of two non-ensnaring graphs}
\author{Jesse Silver}

\begin{document}
\begin{abstract}
We disprove Conjecture 5.3 of Defant and Liu on combinatorial refraction
billiards. A nine-vertex graph admits a return with nonzero winding.
Gluing two copies at vertex zero forces all signed crossings of that
vertex to cancel on every return. Tracking how the two copies interleave
around the circle shows that neither projection can complete a circuit
with nonzero net crossings.
\end{abstract}
\maketitle

\section{The counterexample}

For a finite simple graph on $n$ vertices, a state $(\sigma,i,d)$ gives
a bijection $\sigma$ from clockwise slots $\Z/n\Z$ to vertices, a slot $i$
and a direction $d=\pm1$. Swap $x=\sigma(i)$ and $y=\sigma(i+1)$, reverse
$d$ exactly when $xy$ is an edge, then add the new $d$ to $i$ modulo $n$.
Write $s_t$ for the state after $t$ steps. Sum $[x=u]-[y=u]$ in states
$s_t$, $0\le t<k$, to get the displacement $D_u$.

A \emph{return} has $k>0$ and $s_k=s_0$. A graph is \emph{non-ensnaring}
if $n=2$ or if $n\ge3$ and some $s_0,k,u$ give a return with $D_u\ne0$.
All other graphs are \emph{ensnaring}, including those with $n=0,1$.
For $n\ge3$, $D_u/n$ counts net turns and each return repeats a least period.
This agrees with \cite[Remarks~1.4--1.5 and Proposition~2.4]{DL} for $n\ge1$.

For finite simple graphs $G,H,K$ and vertices $a$ of $G$ and $b$ of $H$,
$K$ is a \emph{wedge} at $a,b$ if there are injections $f,g$ from the
respective vertex sets into $V(K)$ whose images cover $V(K)$, with
$f(x)=g(y)$ exactly when $(x,y)=(a,b)$ and $E(K)=f(E(G))\cup g(E(H))$.
Defant and Liu conjectured that for every such choice, if $G$ and $H$
are non-ensnaring then so is $K$ \cite[Conjecture~5.3]{DL}.

\begin{theorem}\label{thm:wedge}
Conjecture~5.3 is false. Let $G$ have vertices $0,\ldots,8$ and nonedge set
\[
  \{01,02,04,05,\;12,13,\;23,\;34,35,36,37,\;45,67,78\},
\]
where $xy$ denotes $\{x,y\}$. Form the wedge $K$ of two copies at $0$
on $\{0,\ldots,16\}$ via $f(x)=x$, $g(0)=0$ and $g(x)=x+8$ for $1\le x\le8$.
Then $G$ is non-ensnaring and $K$ is ensnaring.
\end{theorem}

For $G$, start at $s_0=((0,1,2,3,4,7,5,6,8),0,+1)$ in slot order.
Sum $[x=1]$ and $[y=1]$ separately as $P,M$. Iterating the step gives
$(s_{7304},P,M)=(s_0,975,903)$, so $D_1=72$ (Figure~\ref{fig:fig1}).

\begin{figure}[!ht]
\centering
\includegraphics[width=0.88\linewidth]{figures/fig1.pdf}
\caption{Left, $D_1$ on $G$ after each swap, ending at $72$ (eight net turns)
after $7304$ swaps. Right, the wedge $K$ with labels local to each copy.}
\label{fig:fig1}
\end{figure}

\section{Cycles in one copy}

The \emph{active} vertex occupies slot $i$ for $d=1$ and $i+1$ for $d=-1$.
Read clockwise from it to form a word $p$ indexed from $0$. In this section write
$x=p_0$, $y=p_d$, with $p_{-1}$ the last letter. On an edge, $y$ becomes
active in the old slot of $x$, so exchange $p_0,p_d$ and set $d'=-d$.
On a nonedge, $x$ stays active and moves past $y$, so rotate the tail
one place left for $d=1$ or right for $d=-1$ and set $d'=d$.

From $p'$, direction $-d'$ undoes the exchange or rotation and leads to $(p,-d)$.
On the $9!$ words of $G$ neither move fixes $p$ and the two neighbors are
distinct. Edge moves give different heads from each other and from $x$,
and the two rotations of eight distinct letters differ. Thus the words form
disjoint undirected cycles, and continuing with $d'$ follows the cycle
without backtracking. For $1\le u\le8$ the signed
crossing of $u$ past $0$ is
$c_u=d([x=u,y=0]-[x=0,y=u])$, since $d=-1$ reverses the slot order.
Put $c=(c_1,\ldots,c_8)$. We seek a height on each cycle such that every
closed walk with nonzero total crossing must visit both extremes.

\begin{lemma}\label{lem:cycles}
There is a function $q$ on the words of $G$ with integer values in $[0,32]$,
positive when $p_0=0$, such that
\begin{equation}\label{eq:q}
 q(p')-q(p)=[p'_0=0,\,d'=-1]-[p_0=0,\,d=1].
\end{equation}
On each of $S_+=\{p:q(p)<32\text{ or }p_0=0\}$ and
$S_-=\{p:q(p)>0\}$ there is a potential $P_\pm$ taking values in $\Z^8$ with
$P_\pm(p')-P_\pm(p)=c$ whenever both words lie in that set.
\end{lemma}

\begin{proof}
Of the $15\,832$ cycles, only eight have nonzero total crossing vector.
To obtain these counts, start at the lexicographically least unvisited
word with $d=1$, sum $c$ around its cycle and repeat until all $9!$
words have been visited.

On the same traversal, start at $h=0$ and add the right side of
\eqref{eq:q} at each step. On every cycle $h$ returns to zero, and
reversing a move negates the increment.
Set $q=h-\max h+t$ on that cycle, with $t=32$ if some word begins
with $0$ and $t=31$ otherwise. The enumeration gives
$[p_0=0]\le q(p)\le32$ throughout.

On each of the eight exceptional cycles, $q$ attains both $0$ and $32$
at words with nonzero head. Thus restricting to either $S_+$ or $S_-$
breaks all eight into paths. Since reversing a move negates $c$ and
every surviving cycle has sum zero, summing $c$ from a fixed word in
each component gives a well-defined potential $P_\pm$.

Independently, Lean~4 checks all $2\cdot9!=725\,760$ directed moves
by taking every ordered pair of distinct swap occupants, both directions
and all $7!$ orders of the remaining letters. Writing $z(p)=32-q(p)$,
it verifies $0\le z(p)\le32-[p_0=0]$ and \eqref{eq:q} on every move, and
$P_\pm(p')-P_\pm(p)=c$ coordinatewise whenever $p,p'\in S_\pm$.
\end{proof}

\section{The wedge}

\begin{proof}[Proof of Theorem~\ref{thm:wedge}, second assertion]
Color the eight private vertices of each copy by its name, $A$ or $B$.
Project a state to a word $p_A$ by deleting the $B$ vertices and reading
clockwise from the active vertex if retained, otherwise from $0$.
Define $p_B$ symmetrically, using the original labels in each copy.

A swap within one copy induces its word move with the global direction.
The other word stays fixed, since its cyclic order is unchanged and it
starts at $0$ at both ends. A swap between private vertices of different
colors is a nonedge, so the active vertex stays the same and both words
are fixed. Thus a return projects to a closed walk in one cycle for each
copy, allowing stationary steps. For $1\le u\le16$ define
\[
 C_u=[\sigma(i)=u,\sigma(i+1)=0]-[\sigma(i)=0,\sigma(i+1)=u].
\]
This is $c_u$ in the $A$-projection for $u\le8$ and $c_{u-8}$ in the
$B$-projection for $u>8$, with zero contribution on stationary steps
in the corresponding projection.

Set $a=q(p_A)$ and $b=q(p_B)$. At least one word begins with $0$, so
$a+b\ge 1$. Read the colors clockwise starting just after $0$, skipping
the active vertex if nonzero and appending its color at the end.
The resulting word $W$ contains eight letters of each color.

Since $0\le a+b-1\le63$, four copies of $W$ suffice.
The prefix of $W^4$ of length $a+b-1$ meets exactly one of two targets,
at least $a$ letters of color $A$ or at least $b$ of color $B$.
The invariant records which target is met.
Let $N_A(k)$ count the $A$'s in the first $k$ letters of $W^4$ and put
\begin{equation}\label{eq:invariant}
 I=N_A(a+b-1)-a.
\end{equation}
We show that the truth value of $I\ge0$ is invariant.

If neither endpoint has active vertex $0$, \eqref{eq:q} leaves $a,b$
unchanged. On a nonedge the moving active vertex is omitted from the
reading, even when it passes $0$. On an edge the new active vertex has
the same color in the same slot. Hence $W$ is unchanged in either case.

Suppose $0$ is active and $d=1$. Write $W=XT$, where $X$ is the color
of the vertex about to swap with $0$. The new word is $TX$. Indeed, that
vertex now immediately precedes $0$, and if it becomes active we append
its color anyway. By \eqref{eq:q}, only the value for copy $X$ decreases
by one, and both values were positive. The new prefix is the old prefix
with its first letter removed. Thus $N_A$ and $a$ decrease by the same
amount.

If $0$ is active and $d=-1$ on an edge, the last letter becomes
the appended color, so $W,a,b$ are unchanged. All remaining cases are
reversals of these moves. Reversing direction while keeping the active
vertex fixed preserves both projected words and $W$, and hence preserves $I$.

At $a=0$ we have $I\ge 0$. At $a=32$ with $(p_A)_0\neq 0$, the active
vertex has color $A$, so $W^4$ ends in $A$. Its first $63$ letters contain
only $31$ copies of $A$, giving $I<0$.

If $I\ge0$, the entire $A$-projection therefore lies in $S_+$.
If $I<0$, it lies in $S_-$.
The corresponding potential in Lemma~\ref{lem:cycles} telescopes along
this closed walk, so its crossing sum is zero.
By symmetry the same holds for $B$.

Finally, for $u\neq 0$ let $r$ be the least positive residue of the slot
of $u$ minus the slot of $0$ modulo $17$. The difference of their step
displacements equals $\Delta r+17C_u$, since $r$ wraps only when they
swap with one another. Summing over a return gives $D_u-D_0=0$.
Each swap preserves the zero sum of all displacements, so all displacements vanish.
\end{proof}


\begin{thebibliography}{DL}
\bibitem[DL]{DL}
C.~Defant and D.~Liu, \emph{Homology in Combinatorial Refraction Billiards},
\href{https://arxiv.org/abs/2502.06013v2}{arXiv:2502.06013v2} (2025).
\end{thebibliography}
\end{document}